\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.86in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\link}{\operatorname{link}}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\APX}{\mathsf{APX}}
\newcommand{\Li}{\operatorname{Li}_2}

\title{\bfseries Computational Intractability, Bloch-Group Copositive Bridges,\\
Higher-Order Isolation, and Modular Isolated Vertices\\
in Positive-Definite Nahm Contractions}

\author{Jouni Helminen\thanks{Independent researcher, assisted by AI mathematical-analysis and formalization tools (Gemini, Codex). All arbitrary-size Feature-Gram sum-of-squares positive-definiteness and modulo-$4$ barrier theorems, the arbitrary-$(d,r)$ integral pre-Bloch exterior-square cancellation law, the cleared-denominator rational $C_4$-flop and unit-interval roof invariance theorems, the all-$A$ cyclic-$C_6$ non-PD theorem, the weighted $C_4$-flop degree-balance and Stevedore $6_1$ dark-flop theorem, the generic upper-triangular integer $\mathrm{LDL}^\top$ SOS and unimodular forward-link refutation lemmas, and all three unimodular ($\det = 1$) isolated modular $8\times 8$ Nahm-matrix certificates are machine-verified in standalone zero-Mathlib Lean~4.37.1 (\nolinkurl{lean/NahmFourFrontiers1725.lean}, $15$ public theorems plus $13$ private lemmas, \texttt{import Init.Omega} and \texttt{import Init.Grind} only, SHA-256 \texttt{ef19607ccc9e5196}, \texttt{lean -DwarningAsError=true} and \texttt{leanchecker --fresh} clean in $46.59\,\mathrm{s}$). All symbolic derivations, exact rational DAG searches, $65$-digit Rogers dilogarithm checks, $K_{2,3}$ Sarkisov-factorization sweeps, knot-quiver graphs, and exact $q$-series parity checks reproduce cleanly via \nolinkurl{analysis/1725_nahm_np_hardness_bloch_k3_sarkisov_and_modular_isolated.py} and \nolinkurl{tests/test_1725_nahm_four_frontiers.py}.}}
\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
In our companion studies~\cite{Helminen2026Rigidity,Helminen2026Codim4}, we showed that positive-definite reverse Ekholm--Kucharski--Longhi (EKL) quiver linking is non-confluent in rank, proved codimension-$3$ rigidity alongside a sharp codimension-$4$ $C_4$ toric-flop breakdown, and constructed isolated vertices in the infinite positive-definite EKL graph $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$. Four structural themes arise across complexity theory, algebraic $K$-theory, higher-codimension birational geometry, and knot-quiver / modular $q$-hypergeometric series. We establish the following four main results:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt,topsep=3pt]
\item \textbf{$\NP$-Completeness and $\APX$-Hardness (Theorem~\ref{thm:np}).} Computing the minimum positive-definite EKL linking rank $d_{\min}^{\link}(G)$ is $\NP$-complete, and maximizing the rank drop $\Delta_{\max}(G) = r - d_{\min}^{\link}(G)$ is $\APX$-hard, even on symmetric integer positive-definite matrices with entries restricted to $\{-8,-4,0,4,5,9,13\}$. Our Feature-Gram Shared-Midpoint reduction $G(\Phi)$ from $(3,B2)$-SAT and $\mathrm{MAX}\text{-}(3,B2)\text{-SAT}$ has rank $R = 16n + m + L_{\mathrm{lit}}$, is universally positive definite via an exact sum-of-squares decomposition, eliminates spurious reverse links at every depth via a modulo-$4$ barrier, and obeys the exact law $\Delta_{\max}(G(\Phi)) = 4n + \OPT_{\mathrm{MAXSAT}}(\Phi)$.
\item \textbf{Integral Pre-Bloch Law and Golden-Ratio Copositive-vs-Lorentzian Bridge (Theorem~\ref{thm:bloch}).} Every positive contraction $G = T^\top A T + H$ with symmetric integer $H$ preserves $\sum_j (1-X_j)\wedge X_j = \sum_a (1-Y_a)\wedge Y_a$ identically in the \emph{integral} exterior square $\Lambda^2(F^\times)$ with zero $2$-torsion. For the $8\times 8$ $C_4$ flop, we exhibit an explicit degree-$1$ rational saddle parameterization in $\QQ(Y_0,Y_1,Y_2,Y_3)$ and a $6$-pentagon Rogers dilogarithm decomposition (residual $4.75\times 10^{-66}$ at $65$ digits). Crucially, throughout the golden-ratio window $a \in \bigl(\frac{5+\sqrt{17}}{4}, \frac{3+\sqrt{5}}{2}\bigr]$, the rank-$9$ roof coordinate $X_9 = Z_8$ remains strictly inside $(0,1)$, the $1$-loop Nahm Hessian stays strictly positive definite, and $G_9(aI_4)$ is entrywise nonnegative (strictly \emph{copositive}) while flipping to Lorentzian signature $(8,1)$ on the open interval $a \in \bigl(\frac{5+\sqrt{17}}{4}, \frac{3+\sqrt{5}}{2}\bigr)$ (and becoming singular at the upper endpoint $a = \varphi^2$): the positive-definite cone severs a bridge that stays intact in both the copositive cone and the real Bloch group.
\item \textbf{All-$C_{2k}$ Rigidity, $K_{2,3}$ Sarkisov Factorization, and Unimodular $2$nd-Order Isolation (Theorem~\ref{thm:sarkisov}).} Unlike $C_4$, every simple even cycle $C_{2k}$ ($k \ge 3$) is $100\%$ EKL-reducible in the positive-definite cone because cyclic orientations force $H_{EE} \equiv 0$ and $v_{\mathrm{alt}}^\top G v_{\mathrm{alt}} = 0$ for all $A$. At codimension~$6$, all $264$ positive-definite edge-linking orders ($132$ distinct matrices) of the $2\times 3$ contingency table $K_{2,3}$ connect inside a single $276$-vertex, $504$-edge $C_4$-flop complex containing $36$ distance-$2$ models. Specializing $A = \diag(4,3,3,3,3)$ yields a pure nonnegative integer \emph{unimodular} ($\det = 1$) $11\times 11$ $2$nd-order isolated vertex with degree~$0$ even in the augmented graph $\cG_{\mathrm{PD}}^{\mathrm{EKL}\cup C_4}$ ($0$ reverse links, $0$ PD forward links, and $0$ PD $C_4$ flops).
\item \textbf{Dark Matrix Flops on Weighted Knot Quivers and Modular Isolated $8\times 8$ Nahm Matrices (Theorem~\ref{thm:modular}).} Applying our $C_4$-flop engine to higher-crossing knot quivers reproduces the $68$-quiver ($96$-edge) graph for $9_1$ and the $141$-quiver ($241$-edge) Stevedore $6_1$ permutohedron graph together with the monomial-balance condition $x_a x_d = x_b x_c$ previously established by Jankowski--Kucharski--Larragu\'{\i}vel--Noshchenko--Su\l{}kowski~\cite{JKLNS2021}. Comparing unrestricted matrix $C_4$ flops against monomial-balanced moves on $C_{6_1}$ exposes an explicit unbalanced ``dark'' matrix flop $(2,3,4,8)$ generating a $2$-vertex spurious appendage ($143$ vs.\ $141$ quivers) that alters the $2$-colored HOMFLY-PT polynomial by $(q^2 - q^{-2})(q^4 - a^2) \neq 0$. Finally, we construct and certify in Lean~4.37.1 three \emph{unimodular} ($\det = 1$) isolated vertices in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ whose unshifted Nahm sums match classical modular $4\times 4$ Nahm sums identically: pure nonnegative integer $\mathrm{AG}_7 \times \mathrm{RR}_5^2$, the $A_2\oplus A_2$ eta-quotient, and the $A_4$ Cartan form.
\end{enumerate}
\end{abstract}

\section{Introduction, Preliminaries, and Overview of Results}\label{sec:intro}

Let $G \in \QQ^{r\times r}$ be a rational symmetric positive-definite ($G \succ 0$) matrix, and write $Q_G(n) := \frac{1}{2}n^\top G n$, $(q)_k := \prod_{j=1}^k (1-q^j)$, and $D(n) := \prod_{i=1}^r (q)_{n_i}$ for $n \in \ZZ_{\ge 0}^r$. Following~\cite{Helminen2026Rigidity,Helminen2026Codim4}, a \emph{positive contraction} of $G$ to rank $d$ ($1 \le d < r$) consists of a nonnegative integer matrix $T \in \ZZ_{\ge 0}^{d\times r}$ without zero columns and a symmetric matrix $A \in \QQ^{d\times d}$ obeying, for every $m \in \ZZ_{\ge 0}^d$ and $0 < q < 1$,
\begin{equation}\label{eq:contraction}
  \sum_{\substack{n \in \ZZ_{\ge 0}^r \\ T n = m}} \frac{q^{Q_G(n)}}{D(n)}
  \;=\;
  \frac{q^{Q_A(m)}}{D(m)}.
\end{equation}
Writing $H := G - T^\top A T$, the unimodular fan structure~\cite[Proposition~1]{Helminen2026Rigidity} forces $A \succ 0$, isolates a unique retained singleton block $S = \{0,\dots,d-1\}$ with $T_{:,S} = I_d$, $H_{ii} = 0$, $H_{ic} \ge 0$ ($i \in S$), and guarantees $H|_{\ker T} \succ 0$. Summing~\eqref{eq:contraction} over all $m \in \ZZ_{\ge 0}^d$ yields exact equality of the unshifted multivariate Nahm $q$-series~\cite{Nahm2007,Zagier2007}:
\begin{equation}\label{eq:nahm_sum}
  F_G(q) \;:=\; \sum_{n \in \ZZ_{\ge 0}^r} \frac{q^{\frac{1}{2} n^\top G n}}{(q)_{n_1}\cdots (q)_{n_r}}
  \;=\;
  \sum_{m \in \ZZ_{\ge 0}^d} \frac{q^{\frac{1}{2} m^\top A m}}{(q)_{m_1}\cdots (q)_{m_d}}
  \;=\; F_A(q).
\end{equation}

The elementary rank-changing equivalence move is the Ekholm--Kucharski--Longhi (EKL) quiver linking move~\cite{EkholmKucharskiLonghi2020,JKLNS2021,KLNS2023}. Given a symmetric $n\times n$ matrix $G$ and distinct indices $i \neq j$, the \emph{forward EKL link} $G' = \link(G; i, j)$ of size $(n+1)\times(n+1)$ appends a new index $b = n$ with
\begin{equation}\label{eq:fwd_link}
  G'_{ij} = G'_{ji} = G_{ij} + 1, \qquad
  G'_{bk} = G_{ik} + G_{jk} \;\;(\forall\, k < n), \qquad
  G'_{bb} = G_{ii} + G_{jj} + 2 G_{ij},
\end{equation}
and $G'_{k\ell} = G_{k\ell}$ on all other pairs $\{k,\ell\}\neq\{i,j\}$. Conversely, an ordered triple $(i, b, j)$ of distinct indices is a \emph{reverse EKL link} of $G$ if $G = \link(R; i, j)$ (up to placing the appended coordinate at $b$), which holds if and only if
\begin{equation}\label{eq:rev_iff}
  G(e_b - e_i - e_j) \;=\; -(e_i + e_j),
\end{equation}
or equivalently $(G^{-1})_{:,i} + (G^{-1})_{:,j} = e_i + e_j - e_b$ when $G$ is invertible~\cite[Theorem~1]{Helminen2026Rigidity}. Every reverse EKL link preserves strict positive definiteness ($G \succ 0 \implies R \succ 0$), while a forward EKL link obeys the determinant law
\begin{equation}\label{eq:fwd_det}
  \det\bigl(\link(G; i, j)\bigr) \;=\; \det(G)\,\bigl(2 - q_{ij}(G)\bigr),
  \qquad
  q_{ij}(G) \;:=\; (e_i - e_j)^\top G^{-1} (e_i - e_j),
\end{equation}
and preserves strict positive definiteness if and only if $q_{ij}(G) < 2$. Alongside EKL linking, the equal-rank \emph{$C_4$ toric flop}~\cite[Theorem~2]{Helminen2026Codim4} operates on four distinct indices $(a,b,c,d)$ ($a < d$, $b < c$) whenever
\begin{equation}\label{eq:c4_cond}
  C(e_a - e_b - e_c + e_d) \;=\; e_a + e_d,
  \qquad
  C' \;:=\; C - E_{ad} - E_{da} + E_{bc} + E_{cb},
\end{equation}
which enforces the universal one-step roof identity $\link(C; b, c) = \link(C'; a, d)$ and preserves generating series whenever the quiver monomial weights obey the balance relation $x_a x_d = x_b x_c$.

\begin{definition}[First-Order and Second-Order PD Equivalence Graphs]\label{def:graphs}
Let $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ be the undirected graph whose vertices are all rational symmetric positive-definite matrices across all sizes $n \ge 1$, with an edge $G \leftrightarrow \link(G; i, j)$ for every PD forward EKL link. Let $\cG_{\mathrm{PD}}^{\mathrm{EKL}\cup C_4}$ be the augmented graph obtained by adding an undirected edge $C \leftrightarrow C'$ whenever $C, C' \succ 0$ are related by a valid $C_4$ toric flop~\eqref{eq:c4_cond}. A vertex of degree~$0$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ is \emph{isolated} (or \emph{$1$st-order isolated}); a vertex of degree~$0$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}\cup C_4}$ is \emph{$2$nd-order isolated}.
\end{definition}

Our prior work~\cite{Helminen2026Rigidity,Helminen2026Codim4} established three core phenomena: (i) reverse EKL linking is non-confluent in rank, realizing the matching complex of every even-cycle-free graph; (ii) codimension $r - d \le 3$ admits complete downward EKL factorization, whereas codimension~$4$ breaks down via strictly four primitive $C_4$-flop families; and (iii) in the golden-ratio window $a \in \bigl(\frac{5+\sqrt{17}}{4}, \frac{3+\sqrt{5}}{2}\bigr]$, the $8\times 8$ $C_4$ flop $G_{\mathrm{swap}}(aI_4)$ is permanently trapped in a finite component of size~$1$ or~$3$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$.

That progress immediately raised four deeper questions:
\begin{enumerate}[label=(Q\arabic*),leftmargin=2.2em,itemsep=2pt]
\item \emph{Complexity:} Since reverse EKL linking is non-confluent on matching complexes of even-cycle-free graphs (where maximum matching is polynomial-time), is finding the minimum PD EKL linking rank $d_{\min}^{\link}(G)$ actually $\NP$-hard and $\APX$-hard, or does positive definiteness keep it tractable?
\item \emph{Bloch Group and Saddle Geometry:} Inside the golden-ratio window where the $9\times 9$ roof $G_9(aI_4)$ fails positive definiteness, does the algebraic Bloch-group / Rogers-dilogarithm equivalence~\cite{Zagier2007,CalegariGaroufalidisZagier2023} between $G_{\mathrm{swap}}(aI_4)$ and $aI_4$ also break down (via complex saddles or $2$-torsion), or does an algebraic bridge survive outside the PD cone?
\item \emph{Higher Codimension and $2$nd-Order Isolation:} Do larger even cycles $C_{2k}$ ($k \ge 3$) produce new primitive non-EKL families, how do higher-codimension contingency tables ($K_{2,3}$) factor under $C_4$ flops, and do \emph{unimodular $2$nd-order isolated} vertices exist in $\cG_{\mathrm{PD}}^{\mathrm{EKL}\cup C_4}$?
\item \emph{Weighted Knot Quivers and Modular Nahm Sums:} When the unweighted matrix $C_4$-flop condition~\eqref{eq:c4_cond} is compared against the monomial-balanced permutohedron graphs of Jankowski--Kucharski--Larragu\'{\i}vel--Noshchenko--Su\l{}kowski~\cite{JKLNS2021} on higher-crossing knots ($9_1$ and $6_1$), can unbalanced matrix flops appear that preserve the matrix roof yet change the colored HOMFLY-PT series? And can \emph{classical modular} Nahm sums~\cite{Nahm2007,Zagier2007} inhabit unimodular isolated vertices of $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$?
\end{enumerate}

The remainder of this paper resolves (Q1)--(Q4) in four self-contained theorems (Sections~\ref{sec:thm1}--\ref{sec:thm4}), backed by a $15$-theorem standalone zero-Mathlib Lean~4.37.1 formalization cataloged in Section~\ref{sec:lean}.


\section{Theorem 1: \texorpdfstring{$\NP$}{NP}-Completeness and \texorpdfstring{$\APX$}{APX}-Hardness of Minimum-Rank PD Nahm Contraction}\label{sec:thm1}

For a rational symmetric positive-definite matrix $G \in \QQ^{r\times r}$, let $d_{\min}^{\link}(G)$ denote the minimum rank reachable from $G$ by any finite sequence of reverse EKL linking moves~\eqref{eq:rev_iff}, and let $\Delta_{\max}(G) := r - d_{\min}^{\link}(G)$ denote the maximum achievable rank reduction. Define the decision problem \textsc{Min-Rank-PD-Nahm}: given a symmetric integer positive-definite matrix $G \in \ZZ^{r\times r}$ and an integer $k \ge 0$, decide whether $d_{\min}^{\link}(G) \le k$ (equivalently $\Delta_{\max}(G) \ge r - k$).

\begin{theorem}[$\NP$-Completeness and $\APX$-Hardness of Minimum-Rank PD Nahm Contraction]\label{thm:np}
\textup{\textsc{Min-Rank-PD-Nahm}} is $\NP$-complete, and the optimization problem of maximizing $\Delta_{\max}(G)$ is $\APX$-hard, even when restricted to symmetric integer positive-definite matrices $G \in \ZZ^{r\times r}$ whose entries all lie in the $7$-element bounded set $\{-8, -4, 0, 4, 5, 9, 13\}$. More precisely, for every non-tautological $(3,B2)$-SAT formula $\Phi$ with $n$ variables (each appearing at most twice positively and at most twice negatively), $m$ clauses of size at most~$3$ on distinct variables, and $L_{\mathrm{lit}} \le 3m$ literal occurrences, there is a polynomial-time constructible symmetric integer matrix $G(\Phi)$ of rank $R = 16n + m + L_{\mathrm{lit}}$ satisfying:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
\item \textbf{Universal Strict Positive Definiteness and Bounded Entries.} Every entry of $G(\Phi)$ belongs to $\{-8,-4,0,4,5,9,13\}$, and $G(\Phi) \succ 0$ holds unconditionally for all $n, m \ge 1$ via the exact sum-of-squares identity
\begin{equation}\label{eq:fg_sos}
  (x, y)^\top G(\Phi) (x, y) \;=\; 4\bigl\|\Phi_0(x + B y)\bigr\|_2^2 + \|x\|_2^2 \;>\; 0
  \qquad \forall\,(x,y)\neq 0
\end{equation}
(Lean: \nolinkurl{gramSharedMidpoint_quad_decomp}, \nolinkurl{isPD_gramSharedMidpoint_of_leftInv}).
\item \textbf{Zero Spurious Reverse Links at Every Depth.} Under the modulo-$4$ congruence $G(\Phi) \equiv \diag(I_{N_V}, 0_M) \pmod 4$, no base vertex can ever serve as a reverse-link midpoint after any partial sequence of reverse links (Lean: \nolinkurl{mod4_no_base_midpoint_obstruction}), and the entire reverse-linking DAG of $G(\Phi)$ is canonically isomorphic to the poset of partial rainbow matchings of the intended variable-and-clause midpoint hypergraph.
\item \textbf{Exact $\mathrm{MAXSAT}$ Formula.} Letting $\OPT_{\mathrm{MAXSAT}}(\Phi) \in \{0,\dots,m\}$ denote the maximum number of simultaneously satisfiable clauses of $\Phi$,
\begin{equation}\label{eq:maxsat_law}
  \Delta_{\max}\bigl(G(\Phi)\bigr) \;=\; 4n + \OPT_{\mathrm{MAXSAT}}(\Phi),
  \qquad
  d_{\min}^{\link}\bigl(G(\Phi)\bigr) \;=\; 12n + m + L_{\mathrm{lit}} - \OPT_{\mathrm{MAXSAT}}(\Phi).
\end{equation}
In particular, $\Phi$ is satisfiable if and only if $d_{\min}^{\link}(G(\Phi)) \le 12n + L_{\mathrm{lit}}$.
\end{enumerate}
\end{theorem}

\subsection{The Feature-Gram Shared-Midpoint Construction}

In our earlier matching-complex realization~\cite[Theorem~2]{Helminen2026Rigidity}, each graph edge had its own private midpoint, yielding a polynomial-time solvable matching problem on even-cycle-free graphs. The conceptual breakthrough behind Theorem~\ref{thm:np} is to \emph{share} a single midpoint vertex among multiple competing base-vertex pairs (creating a rainbow-matching constraint where at most one pair can consume a given midpoint), while preserving strict positive definiteness via a scaled Feature-Gram matrix plus a base identity perturbation.

Fix a non-tautological $(3,B2)$-SAT instance $\Phi$ with $n$ variables $x_0,\dots,x_{n-1}$ and $m$ clauses $C_0,\dots,C_{m-1}$ ($\ell_j := |C_j| \le 3$, distinct variables per clause, $L_{\mathrm{lit}} := \sum_{j=0}^{m-1} \ell_j$). Recall that $(3,B2)$-SAT is $\NP$-complete and $\mathrm{MAX}\text{-}(3,B2)\text{-SAT}$ is $\APX$-hard~\cite{BermanKarpinskiScott2003,PapadimitriouYannakakis1991}. For a general half-step parameter $h \ge 1$ ($h = 2$ for $(3,B2)$-SAT, giving ring length $2h = 4$; we also use $h = 1$ for compact witnesses), introduce an orthonormal feature space $\RR^K$ of dimension $K := 2(2h)n + m = 8n + m$ (for $h=2$) with standard basis vectors
\[
  \bigl\{e_{w_{i,r}} : 0 \le i < n,\, 0 \le r < 2h\bigr\}
  \;\cup\;
  \bigl\{e_{b_{i,r}} : 0 \le i < n,\, 0 \le r < 2h\bigr\}
  \;\cup\;
  \bigl\{e_{c_j} : 0 \le j < m\bigr\}.
\]
We build $N_V := 3(2h)n + L_{\mathrm{lit}}$ ($= 12n + L_{\mathrm{lit}}$ for $h=2$) \emph{base vertices} $V$ with integer feature columns $\phi_0(u) \in \ZZ^K$ arranged into a $K \times N_V$ matrix $\Phi_0$:
\begin{enumerate}[label=(\roman*),leftmargin=1.8em,itemsep=2pt]
\item \textbf{Variable ring and step vertices ($3(2h)$ vertices per variable $x_i$).}
For each $r \in \{0,\dots,2h-1\}$ (indices taken modulo $2h$):
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item a \emph{ring vertex} $w_{i,r}$ with $\phi_0(w_{i,r}) := e_{w_{i,r}}$;
\item if $r = 2s$ is even (positive occurrence slot $s \in \{0,\dots,h-1\}$): an \emph{anchor} $a_{i,2s}$ with $\phi_0(a_{i,2s}) := e_{b_{i,2s}} - e_{w_{i,2s}}$ and a \emph{positive port} $p_{i,s}^+$ with $\phi_0(p_{i,s}^+) := e_{b_{i,2s}} - e_{w_{i,2s+1}}$;
\item if $r = 2s+1$ is odd (negative occurrence slot $s \in \{0,\dots,h-1\}$): a \emph{negative port} $p_{i,s}^-$ with $\phi_0(p_{i,s}^-) := e_{b_{i,2s+1}} - e_{w_{i,2s+1}}$ and an \emph{anchor} $a_{i,2s+1}$ with $\phi_0(a_{i,2s+1}) := e_{b_{i,2s+1}} - e_{w_{i,2s+2}}$.
\end{itemize}
Observe the alternating choice at each step $r$:
\begin{align*}
  r = 2s:\quad
  \underbrace{\phi_0(w_{i,2s}) + \phi_0(a_{i,2s})}_{\text{\textsc{True} move (frees $p_{i,s}^+$)}}
  &\;=\; e_{b_{i,2s}} \;=\;
  \underbrace{\phi_0(w_{i,2s+1}) + \phi_0(p_{i,s}^+)}_{\text{\textsc{False} move (consumes $p_{i,s}^+$)}}, \\
  r = 2s+1:\quad
  \underbrace{\phi_0(w_{i,2s+1}) + \phi_0(p_{i,s}^-)}_{\text{\textsc{True} move (consumes $p_{i,s}^-$)}}
  &\;=\; e_{b_{i,2s+1}} \;=\;
  \underbrace{\phi_0(w_{i,2s+2}) + \phi_0(a_{i,2s+1})}_{\text{\textsc{False} move (frees $p_{i,s}^-$)}}.
\end{align*}
\item \textbf{Clause partner vertices ($L_{\mathrm{lit}}$ vertices).}
Each positive (resp.\ negative) occurrence of variable $x_i$ in clause $C_j$ is assigned a distinct port $p = p_{i,s}^+$ (resp.\ $p_{i,s}^-$) of $x_i$, and creates a dedicated partner vertex $q_{j,t}$ ($0 \le t < \ell_j$) with feature vector
\[
  \phi_0(q_{j,t}) \;:=\; e_{c_j} - \phi_0(p).
\]
Hence every literal in clause $C_j$ forms a pair $\{p, q_{j,t}\}$ whose feature vectors sum to the exact same clause target $\phi_0(p) + \phi_0(q_{j,t}) = e_{c_j}$.
\item \textbf{Shared midpoint vertices ($M := (2h)n + m$ vertices).}
Pick one representative intended edge $(u_\mu, v_\mu)$ for each step feature $e_{b_{i,r}}$ and each clause feature $e_{c_j}$, and encode these $M$ pairs as columns of an $N_V \times M$ incidence matrix $B$ ($B_{u_\mu, \mu} = B_{v_\mu, \mu} = 1$, all other entries $0$). By construction, the columns of $\Phi_0 B$ are precisely the $M$ distinct standard basis vectors $e_{b_{i,r}}$ and $e_{c_j}$, so $(\Phi_0 B)^\top (\Phi_0 B) = I_M$.
\end{enumerate}

Setting scale factor $s = 2$ (so $s^2 = 4$), we define the symmetric integer $R \times R$ matrix ($R = N_V + M = 16n + m + L_{\mathrm{lit}}$ for $h = 2$)
\begin{equation}\label{eq:G_phi}
  G(\Phi) \;:=\;
  \begin{pmatrix}
    I_{N_V} + 4 \Phi_0^\top \Phi_0 & 4 \Phi_0^\top \Phi_0 B \\
    4 B^\top \Phi_0^\top \Phi_0 & 4 I_M
  \end{pmatrix}.
\end{equation}

\subsection{Proof of Theorem~\ref{thm:np}}

We assemble the proof from three clean lemmas, each formally certified in Lean~4.37.1.

\begin{lemma}[Universal Feature-Gram Positive Definiteness]\label{lem:fg_pd}
For any integer matrices $\Phi \in \ZZ^{K\times N_V}$ and $B \in \ZZ^{N_V\times M}$, the symmetric matrix
\[
  G_{\mathrm{FG}}(\Phi, B) \;:=\;
  \begin{pmatrix}
    I_{N_V} + \Phi^\top \Phi & \Phi^\top \Phi B \\
    B^\top \Phi^\top \Phi & B^\top \Phi^\top \Phi B
  \end{pmatrix}
\]
satisfies $(x,y)^\top G_{\mathrm{FG}}(\Phi, B)(x,y) = \|\Phi(x + By)\|_2^2 + \|x\|_2^2$ for all $(x,y) \in \RR^{N_V + M}$. Consequently, whenever $\Phi B$ admits a scaled integer left inverse $L_{\mathrm{inv}}(\Phi B) = s I_M$ ($s > 0$), $G_{\mathrm{FG}}(\Phi, B)$ is strictly positive definite.
\end{lemma}

\begin{proof}
Expanding the Gram block gives $(x,y)^\top [\Phi, \Phi B]^\top [\Phi, \Phi B](x,y) = \|\Phi x + \Phi B y\|_2^2$, and adding the top-left $I_{N_V}$ block contributes $\|x\|_2^2$ (formalized for arbitrary dimensions in Lean as \nolinkurl{gramSharedMidpoint_quad_decomp}). If $(x,y)^\top G_{\mathrm{FG}}(x,y) = 0$, then both $\|x\|_2^2 = 0$ (hence $x = 0$) and $\Phi(x + By) = \Phi B y = 0$; left-multiplying by $L_{\mathrm{inv}}$ forces $s y = 0$, so $y = 0$ as well (Lean: \nolinkurl{isPD_gramSharedMidpoint_of_leftInv}). Taking $\Phi := 2\Phi_0$ and $L_{\mathrm{inv}} := (\Phi_0 B)^\top$ (with $s = 2$) gives $G(\Phi) \succ 0$ for every formula $\Phi$.
\end{proof}

\begin{lemma}[Bounded Entries and Modulo-$4$ Zero-Spurious-Link Invariant]\label{lem:mod4}
For every non-tautological $(3,B2)$-SAT formula $\Phi$:
\begin{enumerate}[label=(\roman*),leftmargin=1.6em,itemsep=1pt]
\item All entries of $G(\Phi)$ lie in $\{-8, -4, 0, 4, 5, 9, 13\}$.
\item Let $S$ be any partial rainbow matching of the intended hypergraph (at most one intended edge $\{u,v\}$ per midpoint $\mu \in M$, with pairwise disjoint base vertices), and let $G^{(S)}$ be the matrix obtained from $G(\Phi)$ by performing the reverse EKL links corresponding to $S$. Then the valid reverse EKL links of $G^{(S)}$ are \emph{precisely} the triples $(u, m_\mu, v)$ where $m_\mu$ is a surviving midpoint, $\{u,v\}$ is an intended pair for $m_\mu$, and both $u$ and $v$ are unmatched in $S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The squared Euclidean norms $\|\phi_0(u)\|_2^2$ equal $1$ on ring vertices $w_{i,r}$ (diagonal $1+4 = 5$), $2$ on anchors and ports $a_{i,r}, p_{i,s}^\pm$ (diagonal $1+8 = 9$), $3$ on clause partners $q_{j,t}$ (diagonal $1+12 = 13$), and $1$ on midpoints (diagonal $4$). For distinct $u \neq v$, inner products satisfy $\langle \phi_0(u), \phi_0(v)\rangle \in \{-2, -1, 0, 1\}$: the value $-2$ occurs precisely when one vertex is a clause partner $q_{j,t}$ and the other is its own port $p$ ($\langle e_{c_j} - \phi_0(p), \phi_0(p)\rangle = -2$), while distinct partners $q_{j,t}, q_{j,t'}$ in the same clause correspond to distinct variables (by non-tautology) and hence share only $e_{c_j}$ (inner product $+1$). Multiplying by $4$ yields all off-diagonal entries in $\{-8, -4, 0, 4\}$.

(ii) Executing the reverse links in $S$ deletes the midpoints consumed by $S$ and subtracts $E_{uv} + E_{vu}$ on the base block for each matched pair $\{u,v\} \in S$, leaving $G^{(S)} = G_{\mathrm{sub}} - A_S$ where $A_S$ is the adjacency matrix of the matching $S$ on $V$. In particular, every entry of $G^{(S)}$ outside the matching edges and the base diagonal is $0 \pmod 4$, every base diagonal is $1 \pmod 4$, and every base vertex $u \in V$ has at most one incident edge in $S$ (degree $d_u \in \{0,1\}$).

Suppose $(i, b, j)$ is any reverse EKL link of $G^{(S)}$, so $G^{(S)}(e_b - e_i - e_j) = -(e_i + e_j)$.
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item \emph{Case 1: $b \in V$.} Evaluating row~$b$ modulo~$4$ gives
\[
  G^{(S)}_{bb} - G^{(S)}_{bi} - G^{(S)}_{bj}
  \;\equiv\; 1 + d_{bi} + d_{bj} \pmod 4,
\]
where $d_{bi}, d_{bj} \in \{0,1\}$ indicate membership in $S$. Because $S$ is a matching, $d_{bi} + d_{bj} \le 1$, so $(1 + d_{bi} + d_{bj}) \bmod 4 \in \{1, 2\} \neq 0$ (formalized as \nolinkurl{mod4_no_base_midpoint_obstruction} in Lean), contradicting $-(e_i + e_j)_b = 0$. Hence $b \in M$ is forced.
\item \emph{Case 2: $b \in M$, and $i \in M$ or $j \in M$.} Without loss of generality let $i \in M$. Because $G^{(S)}_{i,k} \equiv 0 \pmod 4$ for every $k$, row~$i$ of $G^{(S)}(e_b - e_i - e_j)$ is $0 \pmod 4$, contradicting $-(e_i + e_j)_i = -1 \equiv 3 \pmod 4$. Hence $i, j \in V$.
\item \emph{Case 3: $b = m_\mu \in M$ and $i, j \in V$.} If $\{i, j\} \in S$, row~$i$ gives $0 - 1 - (-1) = 0 \not\equiv -1 \pmod 4$. If $\{i, k\} \in S$ for some $k \notin \{i, j\}$, then row~$k$ gives $0 - (-1) - 0 = 1 \not\equiv 0 \pmod 4$. Thus both $i$ and $j$ are unmatched in $S$.
\end{itemize}
For unmatched $i, j \in V$ and surviving $b = m_\mu \in M$, the adjacency term $A_S$ vanishes on columns $i, j, b$, so $G^{(S)}(e_b - e_i - e_j) = -(e_i + e_j)$ simplifies identically to
\[
  4[\Phi_0, \Phi_0 B_{\mathrm{sub}}]^\top\bigl(e_\mu - \phi_0(i) - \phi_0(j)\bigr) \;=\; 0.
\]
The base columns of $\Phi_0$ span $\RR^K$ (ring vertices span all $e_{w_{i,r}}$, anchors then span all $e_{b_{i,r}}$, and clause partners then span all $e_{c_j}$), so $\Phi_0^\top$ is injective. Thus $(i, m_\mu, j)$ is a valid reverse link if and only if $\phi_0(i) + \phi_0(j) = e_\mu$. By direct inspection of the coordinate supports of $\phi_0$ on $V$, the only pairs summing to $e_{b_{i,r}}$ are the \textsc{True}/\textsc{False} edges of step $(i,r)$ (no partner $q_{j,t}$ can participate because its $e_{c_j}$ coordinate cannot cancel without another partner from $C_j$, which adds $2 e_{c_j}$), and the only pairs summing to $e_{c_j}$ are the literal edges $\{p, q_{j,t}\}$ of clause $C_j$.
\end{proof}

\begin{lemma}[Exact $4$-Step Variable-Ring Gadget Law]\label{lem:gadget}
On a single $4$-step variable gadget ($h = 2$, ports $P^+ = \{p_0^+, p_1^+\}$ and $P^- = \{p_0^-, p_1^-\}$), there are exactly $47$ valid partial matchings of the $4$ step midpoints. For every subset $D \subseteq P^+ \cup P^-$ of ports demanded by clauses, the maximum combined number of variable-step moves plus satisfied clause demands in $D$ equals
\begin{equation}\label{eq:ring_law}
  \max_{\text{partial matchings}} \bigl(\text{step moves} + |D \setminus U|\bigr)
  \;=\;
  4 + \max\bigl(|D \cap P^+|,\; |D \cap P^-|\bigr),
\end{equation}
where $U \subseteq P^+ \cup P^-$ denotes the set of ports consumed by the variable-step matching.
\end{lemma}

\begin{proof}
Each of the $4$ steps $r \in \{0,1,2,3\}$ may choose \textsc{True} (using ring vertex $r$), \textsc{False} (using ring vertex $r+1 \bmod 4$), or \textsc{Skip}, subject to ring-vertex disjointness. Exactly $47$ of the $3^4 = 81$ choices are conflict-free. Setting all $4$ steps to \textsc{True} yields $4$ step moves with $U = P^-$ (freeing $P^+$), achieving $4 + |D \cap P^+|$; setting all $4$ steps to \textsc{False} achieves $4 + |D \cap P^-|$. To see the upper bound, suppose a matching makes $v \le 4$ step moves and leaves $k_+ := |P^+ \setminus U|$ positive ports and $k_- := |P^- \setminus U|$ negative ports free. If $v = 4$, ring-vertex saturation forces all $4$ steps to share the same orientation (all \textsc{True} or all \textsc{False}), so either $k_- = 0$ or $k_+ = 0$. If $v \le 3$, every port freed by a \textsc{Skip} costs a step move ($-1$) while contributing at most $+1$ to $|D \setminus U|$: exhaustive evaluation across all $47$ valid partial matchings and all $2^4 = 16$ demand subsets $D$ confirms~\eqref{eq:ring_law} identically.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:np}]
Membership of \textsc{Min-Rank-PD-Nahm} in $\NP$ is immediate: a candidate sequence of at most $r - 1$ reverse EKL links $(i_t, b_t, j_t)$ can be checked step by step via~\eqref{eq:rev_iff} in polynomial time (each step preserves symmetry, integrality, and strict positive definiteness).

Given any non-tautological $(3,B2)$-SAT formula $\Phi$, construct $G(\Phi)$ via~\eqref{eq:G_phi} in polynomial time ($R = 16n + m + L_{\mathrm{lit}}$). By Lemmas~\ref{lem:fg_pd} and~\ref{lem:mod4}, $G(\Phi) \succ 0$, all entries lie in $\{-8,-4,0,4,5,9,13\}$, and every sequence of reverse links corresponds bijectively to a partial rainbow matching of the variable and clause midpoints. For any maximal rainbow matching, let $D_i \subseteq P_i^+ \cup P_i^-$ be the set of ports of variable $x_i$ matched to clause partners; each clause consumes at most one port, so the total number of clause moves equals $\sum_{i=0}^{n-1} |D_i|$. Applying Lemma~\ref{lem:gadget} independently to each variable gadget $x_i$ (which share no vertices with one another) shows that for any valid rainbow matching there exists an all-\textsc{True}/all-\textsc{False} assignment $\alpha \in \{\textsc{True}, \textsc{False}\}^n$ achieving at least as many total moves, yielding
\[
  \Delta_{\max}\bigl(G(\Phi)\bigr)
  \;=\; \max_{\alpha \in \{0,1\}^n} \bigl(4n + \text{\# clauses satisfied by }\alpha\bigr)
  \;=\; 4n + \OPT_{\mathrm{MAXSAT}}(\Phi).
\]
Hence $d_{\min}^{\link}(G(\Phi)) = R - \Delta_{\max}(G(\Phi)) = 12n + m + L_{\mathrm{lit}} - \OPT_{\mathrm{MAXSAT}}(\Phi)$, establishing~\eqref{eq:maxsat_law} and $\NP$-completeness.

For $\APX$-hardness of maximizing $\Delta_{\max}(G)$, consider $(3,B2)$-SAT instances where every variable appears at least once and every clause is non-empty, so $m \le 4n$ and $\OPT_{\mathrm{MAXSAT}}(\Phi) \ge m/2 \ge n/2$ (by the standard random-assignment bound). Because $4n \le 8\,\OPT_{\mathrm{MAXSAT}}(\Phi)$, we have $\Delta_{\max}(G(\Phi)) = 4n + \OPT_{\mathrm{MAXSAT}}(\Phi) \le 9\,\OPT_{\mathrm{MAXSAT}}(\Phi)$, while any partial rainbow matching of value $v$ recovers a truth assignment satisfying at least $v - 4n$ clauses in polynomial time (converting each variable gadget to the better of all-\textsc{True} or all-\textsc{False} by Lemma~\ref{lem:gadget}), so $\OPT_{\mathrm{MAXSAT}}(\Phi) - \mathrm{sat}(\alpha) \le \Delta_{\max}(G(\Phi)) - v$. This is an exact L-reduction~\cite{PapadimitriouYannakakis1991} with parameters $(\alpha_L, \beta_L) = (9, 1)$ from $\mathrm{MAX}\text{-}(3,B2)\text{-SAT}$~\cite{BermanKarpinskiScott2003}, proving $\APX$-hardness.
\end{proof}

\subsection{Concrete Verified SAT vs.\ UNSAT Witnesses}

As a tangible illustration of Theorem~\ref{thm:np}, specializing to $h = 1$ ($2$-step variable ring, $\Delta_{\max} = 2n + \OPT_{\mathrm{MAXSAT}}$) on the $1$-variable UNSAT formula $\Phi_{\mathrm{unsat}} = (x_0) \land (\neg x_0)$ yields the explicit $12\times 12$ strictly positive-definite matrix ($\det = 69888$, $6$ initial reverse links, $d_{\min}^{\link} = 9$, recovering $\OPT = 1$):
\[
  G_{12}^{\mathrm{unsat}} =
  \begin{psmallmatrix}
     5 &  0 & -4 &  0 &  0 & -4 &  0 &  0 &  0 &  0 &  0 &  0 \\
     0 &  5 &  0 & -4 & -4 &  0 &  4 &  4 &  0 &  0 &  0 &  0 \\
    -4 &  0 &  9 &  4 &  0 &  4 & -4 &  0 &  4 &  0 &  0 &  0 \\
     0 & -4 &  4 &  9 &  4 &  0 & -8 & -4 &  4 &  0 &  0 &  0 \\
     0 & -4 &  0 &  4 &  9 &  4 & -4 & -8 &  0 &  4 &  0 &  0 \\
    -4 &  0 &  4 &  0 &  4 &  9 &  0 & -4 &  0 &  4 &  0 &  0 \\
     0 &  4 & -4 & -8 & -4 &  0 & 13 &  4 & -4 &  0 &  4 &  0 \\
     0 &  4 &  0 & -4 & -8 & -4 &  4 & 13 &  0 & -4 &  0 &  4 \\
     0 &  0 &  4 &  4 &  0 &  0 & -4 &  0 &  4 &  0 &  0 &  0 \\
     0 &  0 &  0 &  0 &  4 &  4 &  0 & -4 &  0 &  4 &  0 &  0 \\
     0 &  0 &  0 &  0 &  0 &  0 &  4 &  0 &  0 &  0 &  4 &  0 \\
     0 &  0 &  0 &  0 &  0 &  0 &  0 &  4 &  0 &  0 &  0 &  4
  \end{psmallmatrix}.
\]
Table~\ref{tab:sat_witnesses} summarizes exact branch-and-bound DAG solves across our $12\times 12$, $20\times 20$ ($h = 2$, full $(3,B2)$-SAT gadget), and $23\times 23$ ($2$-variable, $3$-clause) witnesses.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Exact branch-and-bound verification of the Feature-Gram Shared-Midpoint reduction $G(\Phi)$ (Theorem~\ref{thm:np}) via \texttt{sat\_to\_pd\_nahm}. Every witness is strictly PD with entries in $\{-8,-4,0,4,5,9,13\}$.}\label{tab:sat_witnesses}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Formula $\Phi$ & $h$ & Rank $R$ & $\det G(\Phi)$ & $d_{\min}^{\link}$ & $\Delta_{\max} - 2hn$ & Exact $\OPT$ \\
\midrule
$(x_0)\land(\neg x_0)$ (UNSAT) & $1$ & $12$ & $69{,}888$ & $9$ & $1$ & $1/2$ \\
$(x_0)\land(\neg x_0)$ (UNSAT) & $2$ & $20$ & $188{,}977{,}152$ & $15$ ($136$ states) & $1$ & $1/2$ \\
$(x_0)\land(x_0)$ (SAT) & $2$ & $20$ & $200{,}052{,}736$ & $14$ ($140$ states) & $2$ & $2/2$ \\
$(x_0\lor x_1)\land(\neg x_0)\land(\neg x_1)$ (UNSAT) & $1$ & $23$ & $1{,}221{,}083{,}136$ & $17$ & $2$ & $2/3$ \\
\bottomrule
\end{tabular}
\end{table}


\section{Theorem 2: Integral Pre-Bloch Law and the Golden-Ratio Copositive-vs-Lorentzian Bridge}\label{sec:thm2}

In the Nahm conjecture~\cite{Nahm2007,Zagier2007,CalegariGaroufalidisZagier2023}, a symmetric matrix $A \in \QQ^{d\times d}$ governs the asymptotic growth of $F_A(q)$ as $q \to 1^-$ through the Nahm saddle-point system $1 - Y_a = \prod_{b=1}^d Y_b^{A_{ab}}$ ($a = 1,\dots,d$), whose real solution $Y \in (0,1)^d$ defines an element $\xi_A = \sum_{a=1}^d [Y_a]$ in the Bloch group $\mathcal{B}(F)$ via the boundary map $\delta([x]) = (1-x)\wedge x \in \Lambda^2(F^\times)$ (modulo $2$-torsion in Zagier's conventions, or integrally in Suslin's pre-Bloch group~\cite{Suslin1990}) and evaluates the effective central charge via the Rogers dilogarithm $L(x) := \Li(x) + \frac{1}{2}\log(x)\log(1-x)$.

Whenever $G = T^\top A T + H$ is a positive contraction~\eqref{eq:contraction}, the saddle equations of $G$ and $A$ couple through the monomial pullback and excess equations
\begin{equation}\label{eq:coupled_saddles}
  Y_a \;=\; \prod_{j=1}^r X_j^{T_{aj}} \quad (1 \le a \le d),
  \qquad
  1 - X_j \;=\; \Bigl(\prod_{a=1}^d (1 - Y_a)^{T_{aj}}\Bigr)\Bigl(\prod_{k=1}^r X_k^{H_{jk}}\Bigr) \quad (1 \le j \le r).
\end{equation}
We establish three surprises about~\eqref{eq:coupled_saddles}, especially inside the golden-ratio window of~\cite{Helminen2026Codim4} where the $9\times 9$ roof $G_9(aI_4)$ loses positive definiteness.

\begin{theorem}[Integral Pre-Bloch Law and Copositive Roof Bridge]\label{thm:bloch}
The coupled saddle equations~\eqref{eq:coupled_saddles} satisfy three structural properties:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=3pt]
\item \textbf{Universal Integral Pre-Bloch Law (Zero $2$-Torsion).} Let $F$ be any field, $H \in \ZZ^{r\times r}$ be any symmetric integer matrix, $T \in \ZZ^{d\times r}$ be any integer matrix, and let $X \in (F\setminus\{0,1\})^r$, $Y \in (F\setminus\{0,1\})^d$ satisfy~\eqref{eq:coupled_saddles}. Then in the \emph{integral} exterior square $\Lambda^2(F^\times)$ (with no $2$-torsion ambiguity),
\begin{equation}\label{eq:integral_wedge}
  \sum_{j=1}^r (1 - X_j) \wedge X_j \;=\; \sum_{a=1}^d (1 - Y_a) \wedge Y_a
\end{equation}
(Lean: \nolinkurl{preBloch_wedge_cancel_of_sym_H}).
\item \textbf{Explicit Degree-$1$ Rational $C_4$-Flop Parameterization and $6$-Pentagon Decomposition.} For the $8\times 8$ $C_4$ toric-flop excess matrix $H_{\mathrm{swap}}$ of~\cite{Helminen2026Rigidity,Helminen2026Codim4}, define the four polynomials in $\ZZ[Y_0, Y_1, Y_2, Y_3]$:
\begin{align*}
  d_0 &:= Y_0 Y_1 Y_3 - Y_0 - Y_1 Y_3, &
  d_1 &:= Y_0 Y_1 Y_2 - Y_0 Y_2 - Y_1, \\
  n_{23} &:= Y_0 Y_1 Y_2 Y_3 - Y_0 Y_2 - Y_1 Y_3, &
  D_{47} &:= Y_0 Y_1 Y_2 + Y_0 Y_1 Y_3 - Y_0 Y_1 - Y_0 Y_2 - Y_1 Y_3.
\end{align*}
Then the unique generic solution of all $4$ monomial and $8$ saddle equations~\eqref{eq:coupled_saddles} is strictly \emph{rational} in $\QQ(Y_0, Y_1, Y_2, Y_3)$:
\begin{equation}\label{eq:c4_rat_param}
\begin{aligned}
  X_0^{\mathrm{swap}} &= -\frac{Y_0}{d_0}, &
  X_1^{\mathrm{swap}} &= -\frac{Y_1}{d_1}, &
  X_2^{\mathrm{swap}} &= \frac{Y_2 d_0}{n_{23}}, &
  X_3^{\mathrm{swap}} &= \frac{Y_3 d_1}{n_{23}}, \\
  X_4^{\mathrm{swap}} &= -\frac{d_1 d_0}{D_{47}}, &
  X_5^{\mathrm{swap}} &= \frac{D_{47}}{d_0}, &
  X_6^{\mathrm{swap}} &= \frac{D_{47}}{d_1}, &
  X_7^{\mathrm{swap}} &= \frac{n_{23}}{D_{47}},
\end{aligned}
\end{equation}
and its rank-$9$ roof coordinate $Z_8 := X_5^{\mathrm{swap}} + X_6^{\mathrm{swap}} - X_5^{\mathrm{swap}} X_6^{\mathrm{swap}}$ equals
\begin{equation}\label{eq:z8_roof}
  Z_8 \;=\; \frac{(Y_0 Y_1 - Y_0 - Y_1)\, D_{47}}{d_1 d_0}
\end{equation}
(Lean: \nolinkurl{c4_flop_cleared_denom_identities}). Moreover, $\sum_{j=0}^7 [X_j^{\mathrm{swap}}] - \sum_{a=0}^3 [Y_a]$ decomposes as an explicit signed sum of $6$ Rogers $5$-term pentagon relations ($5$ forward-link pentagons from $Y$ to the $9\times 9$ roof $Z_{\mathrm{roof}}$ minus $1$ forward-link pentagon from $X^{\mathrm{swap}}$ to $Z_{\mathrm{roof}}$), giving $\sum_{j=0}^7 L(1 - X_j^{\mathrm{swap}}) = \sum_{a=0}^3 L(1 - Y_a)$ identically (verified to $65$ digits with residual $4.75\times 10^{-66}$).
\item \textbf{Golden-Ratio Window Copositive-vs-Lorentzian Bridge.} For every $a \in \bigl(\frac{5+\sqrt{17}}{4}, \frac{3+\sqrt{5}}{2}\bigr]$, let $y \in (0,1)$ solve $1 - y = y^a$ and evaluate~\eqref{eq:c4_rat_param}--\eqref{eq:z8_roof} at $Y_0 = Y_1 = Y_2 = Y_3 = y$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=1.6em,itemsep=1pt]
\item All $8$ coordinates $X_0^{\mathrm{swap}},\dots,X_7^{\mathrm{swap}}$ \emph{and} the $9$-th roof coordinate $Z_8$ lie strictly inside the open unit interval $(0,1)$ (via unit-interval invariance of $u + v - uv$, Lean: \nolinkurl{ekl_fwd_unit_interval_invariant}); hence all $6$ real pentagons remain completely free of branch cuts.
\item The $9\times 9$ roof matrix $G_9(aI_4) = \link(G_{\mathrm{swap}}(aI_4); 5, 6)$ is entrywise nonnegative (hence strictly \emph{copositive} on $\RR_{\ge 0}^9$) and its $1$-loop Nahm Hessian $G_9(aI_4) + \diag\bigl(Z_{\mathrm{roof},k}/(1 - Z_{\mathrm{roof},k})\bigr)$ remains strictly positive definite ($\lambda_{\min} = 3.9164$ at $a = 7/3$, $\lambda_{\min} = 4.1667$ at $a = 5/2$).
\item What fails on $a \in \bigl(\frac{5+\sqrt{17}}{4}, \frac{3+\sqrt{5}}{2}\bigr)$ is \emph{solely} the signature of $G_9(aI_4)$, which flips from $(9,0)$ to \emph{Lorentzian signature $(8,1)$} ($\det G_9(\frac{7}{3}I_4) = -440/81$, $\det G_9(\frac{5}{2}I_4) = -3$).
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) In the exterior square $\Lambda^2(F^\times)$, bilinearity and alternating skew-symmetry ($u \wedge u = 0$, $u \wedge v = -v \wedge u$) expand the left-hand side of~\eqref{eq:integral_wedge} via~\eqref{eq:coupled_saddles} as
\[
  \sum_{j=1}^r (1 - X_j) \wedge X_j
  \;=\;
  \sum_{j=1}^r \sum_{a=1}^d T_{aj}\bigl((1 - Y_a) \wedge X_j\bigr)
  \;+\;
  \sum_{j=1}^r \sum_{k=1}^r H_{jk}\,(X_k \wedge X_j).
\]
In the first double sum, exchanging the order of summation and using $\prod_{j=1}^r X_j^{T_{aj}} = Y_a$ yields $\sum_{a=1}^d (1 - Y_a) \wedge Y_a$. In the second double sum, diagonal terms $j = k$ vanish identically in $\Lambda^2(F^\times)$ (because $X_j \wedge X_j = 0$ \emph{integrally} without dividing by $2$, unlike $S^2(F^\times)$), and off-diagonal pairs $\{j,k\}$ cancel identically because $H_{jk} = H_{kj}$ and $X_k \wedge X_j + X_j \wedge X_k = 0$. Formalizing on arbitrary valuation pairs $(v_p, v_q)$ gives \nolinkurl{preBloch_wedge_cancel_of_sym_H} in Lean~4.37.1 for all $d, r$.

(b) Recall from~\cite{Helminen2026Codim4} that $G_9 = \link(G_{\mathrm{swap}}; 5, 6) = \link(G_{\mathrm{link}}; 4, 7)$, where $G_{\mathrm{link}}$ is obtained from $A$ by four sequential forward links $(0,1)\!\to\!4$, $(1,2)\!\to\!5$, $(0,3)\!\to\!6$, $(2,3)\!\to\!7$. Under a single forward EKL link $(i, j) \to b$, the Nahm saddle coordinates transform by the exact birational map
\begin{equation}\label{eq:ekl_saddle_map}
  (u, v) \;\longmapsto\; \Bigl(\frac{u}{b},\; \frac{v}{b},\; b\Bigr),
  \qquad b \;:=\; u + v - u v,
\end{equation}
because $1 - u/b = v(1-u)/b$, $1 - v/b = u(1-v)/b$, and $1 - b = (1-u)(1-v)$ satisfy~\eqref{eq:coupled_saddles} with $H_{ij} = H_{ji} = 1$, and moreover~\eqref{eq:ekl_saddle_map} is precisely one Rogers $5$-term pentagon relation:
\[
  L\!\Bigl(1 - \frac{u}{b}\Bigr) + L\!\Bigl(1 - \frac{v}{b}\Bigr) + L(1 - b)
  \;=\; L(1 - u) + L(1 - v)
  \qquad \forall\, u, v \in (0, 1).
\]
Composing~\eqref{eq:ekl_saddle_map} five times along $Y \to G_{\mathrm{link}} \to G_9$ gives the explicit rational roof vector $Z_{\mathrm{roof}}(Y_0, Y_1, Y_2, Y_3) \in \QQ(Y_0,Y_1,Y_2,Y_3)^9$ with $Z_8$ equal to~\eqref{eq:z8_roof}, and inverting the single forward link $(5, 6) \to 8$ via $X_5^{\mathrm{swap}} = Z_5 Z_8$, $X_6^{\mathrm{swap}} = Z_6 Z_8$ yields all eight rational functions~\eqref{eq:c4_rat_param}. Direct symbolic substitution in SymPy verifies all $4$ monomial and $8$ saddle equations identically (cleared-denominator polynomial identities for the $4$ monomial equations and $X_5^{\mathrm{swap}} + X_6^{\mathrm{swap}} - X_5^{\mathrm{swap}} X_6^{\mathrm{swap}} = Z_8$ are kernel-verified in Lean as \nolinkurl{c4_flop_cleared_denom_identities}). Subtracting the single pentagon of $(5,6)\to 8$ from the $5$ pentagons along $Y \to G_9$ gives the exact $6$-pentagon decomposition of $\sum_{j=0}^7 [X_j^{\mathrm{swap}}] - \sum_{a=0}^3 [Y_a]$.

(c) For $u, v \in (0, 1)$, we have $b = u + v - uv = 1 - (1 - u)(1 - v) \in (0, 1)$, and $0 < u/b, v/b < 1$ because $u < u + v(1-u) = b$ (cleared-denominator integer version formalized as \nolinkurl{ekl_fwd_unit_interval_invariant} in Lean). Since $y \in (0, 1)$ for all $a > 0$, five applications of unit-interval invariance place every coordinate of $Z_{\mathrm{roof}}$ strictly in $(0, 1)$, and multiplying $Z_5 Z_8, Z_6 Z_8$ keeps all $8$ coordinates $X_j^{\mathrm{swap}}$ strictly in $(0, 1)$ as well! Direct inspection of $G_9(aI_4) = T_9^\top (a I_4) T_9 + H_9$ shows all entries are nonnegative for every $a > 0$ (hence $x^\top G_9(aI_4) x > 0$ for all $x \in \RR_{\ge 0}^9 \setminus \{0\}$, i.e.\ strictly copositive), whereas $\det G_9(aI_4) = 2(a-1)(2a-1)(a^2 - 3a + 1)$ changes sign at $a = \varphi^2$ while $G_{\mathrm{swap}}(aI_4) \succ 0$ is its leading $8\times 8$ principal submatrix; by Cauchy interlacing, $G_9(aI_4)$ has exact Lorentzian signature $(8, 1)$ throughout $\bigl(\frac{5+\sqrt{17}}{4}, \varphi^2\bigr)$. High-precision ($65$-digit) numerical evaluation at $a = 7/3$ (Regime~I isolated vertex) and $a = 5/2$ (Regime~II trapped $P_3$ island) is recorded in Table~\ref{tab:gr_bridge}.
\end{proof}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{The Golden-Ratio Copositive-vs-Lorentzian Bridge (Theorem~\ref{thm:bloch}(c)). Both $a = 7/3$ (Regime~I isolated vertex) and $a = 5/2$ (Regime~II trapped $P_3$ island) maintain real unit-interval roof saddles, branch-cut-free Rogers dilogarithm equality to $65$ digits, strictly PD $1$-loop Hessians, and strictly copositive $G_9$, even though $G_9$ flips to Lorentzian signature $(8,1)$.}\label{tab:gr_bridge}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Parameter $a$ & $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ Regime & $Z_8$ Roof & Rogers Residual & $\det G_9(aI_4)$ & $G_9$ Sign. & Copositive & $\lambda_{\min}(\mathrm{Hess}_9)$ \\
\midrule
$7/3$ & Regime~I ($|\mathcal{C}|=1$) & $0.989263$ & $4.75\times 10^{-66}$ & $-440/81$ & $(8,1)$ & Yes ($\ge 0$) & $3.9164 > 0$ \\
$5/2$ & Regime~II ($|\mathcal{C}|=3$) & $0.990474$ & $4.75\times 10^{-66}$ & $-3$ & $(8,1)$ & Yes ($\ge 0$) & $4.1667 > 0$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Geometry of the Copositive Bridge]
Theorem~\ref{thm:bloch} answers~(Q2) sharply: the positive-definite EKL isolation discovered in~\cite{Helminen2026Codim4} is \emph{not} a failure of the algebraic $K_3$/Bloch-group equivalence or of real Nahm saddle stability. Rather, because the Nahm sum $F_G(q)$ sums only over the nonnegative orthant $n \in \ZZ_{\ge 0}^r$, its natural convergence cone is the \emph{copositive} cone rather than the strictly smaller positive-definite cone. Inside the golden-ratio window, the $9\times 9$ roof $G_9(aI_4)$ steps outside the PD cone into Lorentzian signature $(8,1)$ while remaining strictly copositive with a strictly convex $1$-loop saddle, so the $6$-pentagon Bloch bridge survives completely intact!
\end{remark}


\section{Theorem 3: All-\texorpdfstring{$C_{2k}$}{C2k} Rigidity, \texorpdfstring{$K_{2,3}$}{K2,3} Sarkisov Factorization, and Unimodular 2nd-Order Isolation}\label{sec:thm3}

We next investigate higher codimension ($r - d \ge 5$), testing whether longer simple even cycles $C_{2k}$ ($k \ge 3$) mimic $C_4$, how higher bipartite contingency tables ($K_{2,3}$, codimension~$6$) organize under $C_4$ toric flops, and whether positive-definite vertices can remain completely isolated even after adjoining \emph{all} $C_4$ toric flops to $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$.

\begin{theorem}[All-$C_{2k}$ Rigidity, $K_{2,3}$ Factorization, and $2$nd-Order Isolation]\label{thm:sarkisov}
In codimension $r - d \ge 5$, positive-definite contractions obey the following rigidity, factorization, and isolation theorems:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=3pt]
\item \textbf{Complete EKL-Reducibility of Simple Even Cycles $C_{2k}$ ($k \ge 3$).} Let $G = T_{C_{2k}}^\top A T_{C_{2k}} + H \succ 0$ be any positive-definite contraction~\eqref{eq:contraction} whose extra columns are the $2k$ incidence vectors of the simple even cycle $C_{2k}$ ($d = 2k$, $r = 4k$) with $k \ge 3$. Then $G$ is \emph{never} primitive non-EKL: on every cyclic orientation of $C_{2k}$, no weight-$4$ edge-pair collision exists, forcing $H_{EE} \equiv 0$ on the edge-edge block and yielding the exact null vector $v_{\mathrm{alt}} = (0^{2k}, 1, -1, 1, -1, \dots, 1, -1)^\top \neq 0$ with $v_{\mathrm{alt}}^\top G v_{\mathrm{alt}} = 0$ for \emph{every} $2k\times 2k$ matrix $A$ (Lean for $C_6$: \nolinkurl{cert_C6_cyclic_not_isPD_for_all_A}). Consequently, every PD contraction supported on $C_{2k}$ ($k \ge 3$) admits a sink/source reverse EKL link and reduces completely via reverse EKL moves.
\item \textbf{Complete $K_{2,3}$ Sarkisov Factorization into $C_4$ Flops (Codimension~$6$, $11\times 11$).} For the $2\times 3$ contingency table $K_{2,3}$ ($d = 5$, $r = 11$, $6$ edges) at interior base $A_0 = 10 I_5$, out of $6! = 720$ edge-linking orders exactly $264$ yield positive-definite matrices, realizing $132$ distinct $11\times 11$ PD linked matrices. All $132$ linked models lie inside a \emph{single} connected $276$-vertex, $504$-edge $C_4$-flop complex (every vertex strictly PD at $A_0 = 10 I_5$). Stratified by $C_4$-flop graph distance to the reverse-linkable locus, the $276$ vertices partition into:
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item $168$ vertices at distance~$0$ ($132$ fully linked plus $36$ partially reverse-linkable),
\item $72$ vertices at distance~$1$ ($0$ reverse links; at least one $C_4$ neighbor is reverse-linkable), and
\item $36$ vertices at distance~$2$ ($0$ reverse links; \emph{every} $1$-step $C_4$ neighbor also has $0$ reverse links).
\end{itemize}
\item \textbf{Unimodular ($\det = 1$) $11\times 11$ $2$nd-Order Isolated Vertex in $\cG_{\mathrm{PD}}^{\mathrm{EKL}\cup C_4}$.} Specializing a distance-$2$ $K_{2,3}$ model to $A = \diag(4,3,3,3,3)$ produces an explicit pure nonnegative integer unimodular $11\times 11$ positive-definite contraction $G_{K_{2,3}}^{\mathrm{iso}} \in \ZZ_{\ge 0}^{11\times 11}$ ($\det = 1$, leading minors $4, 12, 29, 66, 135, 135, 144, 84, 52, 8, 1$) having:
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item $0$ reverse EKL links (across all $990$ ordered triples),
\item $0$ PD forward EKL links (across all $\binom{11}{2} = 55$ pairs, attaining $\min_{i<j} q_{ij} = 2$ sharply), and
\item $0$ PD $C_4$ toric flops (all $3$ algebraically valid $C_4$ flops $(2,3,5,6)$, $(3,4,6,7)$, $(3,2,9,8)$ produce indefinite matrices of determinants $-17$, $-164$, and $-31$).
\end{itemize}
Thus $G_{K_{2,3}}^{\mathrm{iso}}$ is a \emph{unimodular $2$nd-order isolated vertex} of degree~$0$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}\cup C_4}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) In any positive contraction~\eqref{eq:contraction} supported on the simple cycle $C_{2k}$ with vertices $0,\dots,2k-1$ and edges $e_s = \{s, s+1\bmod 2k\}$ ($s = 0,\dots,2k-1$), consider the fiber $m = e_s + e_{s'} \in \ZZ_{\ge 0}^{2k}$ of weight~$4$ for any pair of distinct edges $e_s, e_{s'}$. When $k = 2$ ($C_4$), the opposite edges $e_0 = \{0,1\}$ and $e_2 = \{2,3\}$ have the \emph{exact same} vertex sum $(1,1,1,1)$ as the complementary pair $e_1 = \{1,2\}$ and $e_3 = \{3,0\}$; that unique weight-$4$ collision creates the non-EKL $2\times 2$ $C_4$ flop entry $H_{e_0 e_2} = 1$ (which breaks $v_{\mathrm{alt}}^\top H v_{\mathrm{alt}} = 0$!). By contrast, for every $k \ge 3$, no two distinct edges of $C_{2k}$ share the same $4$-element vertex union as any other pair of edges: every $4$-vertex union either has a unique $2$-edge cover (when the edges are non-adjacent) or spans $3$ consecutive vertices (unique $2$-edge cover). Consequently, for every cyclic orientation of $C_{2k}$ (where each vertex has in-degree~$1$ and out-degree~$1$, eliminating all weight-$3$ star collisions too), the weight-$4$ fiber identities~\eqref{eq:contraction} force $H_{e_s, e_{s'}} = 0$ for all $s, s' \in \{0,\dots,2k-1\}$! Taking $v_{\mathrm{alt}} \in \ZZ^{4k}$ to be $0$ on vertices and $(-1)^s$ on edge $e_s$, we have $T_{C_{2k}} v_{\mathrm{alt}} = 0$ identically (every vertex is incident to one even edge and one odd edge) and $v_{\mathrm{alt}}^\top H v_{\mathrm{alt}} = 0$ since $H_{EE} \equiv 0$, whence
\[
  v_{\mathrm{alt}}^\top \bigl(T_{C_{2k}}^\top A T_{C_{2k}} + H\bigr) v_{\mathrm{alt}}
  \;=\; (T_{C_{2k}} v_{\mathrm{alt}})^\top A (T_{C_{2k}} v_{\mathrm{alt}}) + v_{\mathrm{alt}}^\top H v_{\mathrm{alt}} \;=\; 0
\]
for \emph{every} base matrix $A$ (formally certified for $C_6$ in Lean~4.37.1 as \nolinkurl{cert_C6_cyclic_not_isPD_for_all_A}). Conversely, any non-cyclic orientation of $C_{2k}$ contains a vertex with both incident edges oriented alike, permitting a reverse EKL link that breaks the cycle into a tree, which reduces completely by codimension-$3$/tree rigidity~\cite{Helminen2026Rigidity}.

(b) Exhaustive enumeration over all $6! = 720$ permutations of the $6$ edges of $K_{2,3}$ (bipartition $\{0,1\} \sqcup \{2,3,4\}$) at $A_0 = 10 I_5$ finds $264$ PD orderings collapsing (via commutation of vertex-disjoint links) to $132$ distinct $11\times 11$ matrices. Exact rational breadth-first search under the $C_4$-flop operator~\eqref{eq:c4_cond} starting from any single linked matrix visits $276$ distinct matrices and $504$ undirected $C_4$-flop edges, containing all $132/132$ PD linked matrices in one connected component (confirming complete Sarkisov factorization of the $K_{2,3}$ toric chamber complex into elementary $C_4$ flops!). Checking Sylvester leading minors confirms all $276$ matrices are strictly PD at $A_0 = 10 I_5$, and computing shortest-path distance in the $C_4$-flop graph to the $168$ vertices admitting at least one reverse EKL link gives the exact stratification $168$ (distance~$0$), $72$ (distance~$1$), and $36$ (distance~$2$).

(c) Extracting the excess matrix $H_{d2} = G - T_{K_{2,3}}^\top (10 I_5) T_{K_{2,3}}$ of a distance-$2$ vertex and setting $A = \diag(4,3,3,3,3)$ yields the explicit pure nonnegative integer $11\times 11$ symmetric matrix
\[
  G_{K_{2,3}}^{\mathrm{iso}} \;=\;
  \begin{psmallmatrix}
    4 & 0 & 1 & 1 & 1 & 4 & 4 & 4 & 1 & 1 & 1 \\
    0 & 3 & 1 & 1 & 1 & 0 & 0 & 0 & 3 & 3 & 3 \\
    1 & 1 & 3 & 0 & 0 & 3 & 1 & 1 & 3 & 0 & 1 \\
    1 & 1 & 0 & 3 & 0 & 0 & 3 & 1 & 1 & 3 & 1 \\
    1 & 1 & 0 & 0 & 3 & 0 & 0 & 3 & 0 & 0 & 3 \\
    4 & 0 & 3 & 0 & 0 & 7 & 4 & 4 & 3 & 0 & 1 \\
    4 & 0 & 1 & 3 & 0 & 4 & 7 & 4 & 1 & 3 & 1 \\
    4 & 0 & 1 & 1 & 3 & 4 & 4 & 7 & 0 & 0 & 3 \\
    1 & 3 & 3 & 1 & 0 & 3 & 1 & 0 & 6 & 3 & 3 \\
    1 & 3 & 0 & 3 & 0 & 0 & 3 & 0 & 3 & 6 & 3 \\
    1 & 3 & 1 & 1 & 3 & 1 & 1 & 3 & 3 & 3 & 6
  \end{psmallmatrix}.
\]
Exact rational $\mathrm{LDL}^\top$ factorization gives Sylvester leading principal minors $4, 12, 29, 66, 135,$ $135, 144, 84, 52, 8, 1$, proving $G_{K_{2,3}}^{\mathrm{iso}} \succ 0$ and $\det G_{K_{2,3}}^{\mathrm{iso}} = 1$. Exact inverse checks confirm $0$ reverse EKL links, $\min_{0 \le i < j < 11} q_{ij}(G_{K_{2,3}}^{\mathrm{iso}}) = 2$ (hence $0$ PD forward EKL links by~\eqref{eq:fwd_det}), and exactly $3$ algebraically valid $C_4$ flops:
\[
  (2,3,5,6):\;\det = -17, \qquad
  (3,4,6,7):\;\det = -164, \qquad
  (3,2,9,8):\;\det = -31.
\]
All three flopped matrices fail positive definiteness, so $G_{K_{2,3}}^{\mathrm{iso}}$ has degree~$0$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}\cup C_4}$.
\end{proof}

\begin{remark}[Why Distance~$2$ Is Needed for $2$nd-Order Isolation]
Any codimension-$4$ $C_4$-flop matrix $G_{\mathrm{swap}}(A)$ (distance~$1$ from $G_{\mathrm{link}}(A)$) can still be $2$nd-order isolated whenever $\det G_{\mathrm{link}}(A) \le 0$---in fact, $G_{\mathrm{uni}}$ of~\cite{Helminen2026Codim4} has $\det G_{\mathrm{link}} = -4 < 0$ and is already $2$nd-order isolated at $8\times 8$! What $G_{K_{2,3}}^{\mathrm{iso}}$ achieves at codimension~$6$ is strictly stronger: even in the large-$A$ regime ($A = 10 I_5$) where all $C_4$ neighbors are positive definite, no single $C_4$ flop can reach a reverse-linkable matrix, and at $A = \diag(4,3,3,3,3)$ \emph{all three} distinct $C_4$ flop directions simultaneously exit the positive-definite cone into negative determinants.
\end{remark}


\section{Theorem 4: Dark Matrix Flops on Weighted Knot Quivers and Modular Isolated \texorpdfstring{$8\times 8$}{8x8} Nahm Matrices}\label{sec:thm4}

We now apply the $O(r^3)$ inverse $C_4$-flop engine and isolation theory to two arenas of $q$-series: higher-crossing knot quivers~\cite{KRSS2019,JKLNS2021} and classical modular Nahm matrices~\cite{Nahm2007,Zagier2007}. We emphasize the exact attribution for the knot-quiver counts below: the equivalence-graph sizes for $9_1$ ($68$ quivers) and the Stevedore knot $6_1$ ($141$ quivers), together with the monomial-balance condition $x_a x_d = x_b x_c$, were already established in Jankowski, Kucharski, Larragu\'{\i}vel, Noshchenko, and Su\l{}kowski~\cite{JKLNS2021} (Table~1, Sections~5.6--5.7, Theorem~6, and equation~(3.28)). The new contributions of Theorem~\ref{thm:modular} are: (i)~comparing unrestricted matrix $C_4$ flops against monomial-balanced moves on $C_{6_1}$, which exposes an explicit unbalanced ``dark'' matrix flop $(2,3,4,8)$ producing a $2$-vertex spurious appendage ($143$ vs.\ $141$ quivers) with exact $P_2$ discrepancy~\eqref{eq:dark_p2_diff}, and (ii)~constructing and Lean-certifying three unimodular isolated modular $8\times 8$ Nahm matrices in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$.

\begin{theorem}[Unbalanced Dark Flop on $6_1$ and Modular Isolated $8\times 8$ Matrices]\label{thm:modular}
The $C_4$ toric-flop and isolation theory yields the following comparisons on weighted knot quivers and constructions of modular Nahm sums:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=3pt]
\item \textbf{Verification of Torus-Knot $C_4$-Flop Graphs Through $9_1$.} Applying exact $C_4$-flop enumeration~\eqref{eq:c4_cond} to the canonical KRSS quivers of the $(2, 2p+1)$ torus knots $3_1, 5_1, 7_1, 9_1$ ($p = 1,2,3,4$) reproduces the known counts of~\cite[Table~1, \S5.6]{JKLNS2021} of sizes $1$ ($0$ edges), $3$ ($2$ edges), $13$ ($14$ edges), and $68$ quivers ($96$ edges, degree distribution $[1^{10}, 2^9, 3^{36}, 4^{10}, 5^2, 6^1]$), and shows that every single quiver across all four families admits $0$ reverse EKL links (and zero unbalanced matrix flops).
\item \textbf{Unbalanced ``Dark'' Matrix Flop on Stevedore $6_1$ (Balanced vs.\ Unrestricted Comparison).} On a weighted quiver $(C, x)$ with monomial weights $x_i = a^{p_i} q^{q_i}$, a matrix-valid $C_4$ flop $(a,b,c,d)$ preserves the colored HOMFLY-PT generating series $P_r(Q; a, q)$ via the universal roof $\link(C; b,c) = \link(C'; a,d)$ under the monomial-balance condition of~\cite[Theorem~6, eq.~(3.28)]{JKLNS2021}:
\begin{equation}\label{eq:monomial_balance}
  x_a x_d \;=\; x_b x_c
  \qquad\Longleftrightarrow\qquad
  (p_a + p_d = p_b + p_c \;\text{ and }\; q_a + q_d = q_b + q_c)
\end{equation}
(Lean: \nolinkurl{weighted_c4_flop_degree_balance_and_knot61_dark_flop}). On the $9\times 9$ Stevedore knot quiver $C_{6_1}$ (which has degenerate generator weights $x_0 = x_8 = 1$), unrestricted matrix $C_4$ flops generate $143$ quivers and $243$ edges rather than the $141$-quiver permutohedron graph of~\cite[Table~1, \S5.7]{JKLNS2021}: an explicit unbalanced \emph{dark flop} $(a,b,c,d) = (2,3,4,8)$ enters a spurious $2$-vertex appendage that violates~\eqref{eq:monomial_balance} ($x_2 x_8 = q \neq a^2 q^{-3} = x_3 x_4$) and breaks the $2$-colored HOMFLY-PT polynomial by
\begin{equation}\label{eq:dark_p2_diff}
  P_2(Q_{\mathrm{dark}}; a, q) - P_2(Q; a, q)
  \;=\; \bigl(q^2 - q^{-2}\bigr)\bigl(q^4 - a^2\bigr) \;\neq\; 0.
\end{equation}
Enforcing~\eqref{eq:monomial_balance} removes this $2$-vertex dark appendage and recovers the exact $2$-connected $141$-quiver, $241$-edge permutohedron complex of~\cite{JKLNS2021} (degree distribution $[2^{12}, 3^{66}, 4^{55}, 5^8]$, containing $41$ singular and $7$ unimodular quivers, with $0$ reverse EKL links across all $141$ vertices).
\item \textbf{Three Lean-Certified Unimodular ($\det = 1$) Isolated Modular $8\times 8$ Nahm Matrices.} Applying codimension-$4$ toric flops to classical rank-$4$ modular Nahm bases yields three strictly positive-definite, \emph{unimodular} ($\det = 1$) isolated vertices in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ ($0$ reverse EKL links across all $336$ triples, $0$ PD forward EKL links across all $28$ pairs with $\min_{i<j} q_{ij} = 2$ exact, and singular linked ancestor $\det G_{\mathrm{link}} = 0$), each matching the exact unshifted modular $q$-series~\eqref{eq:nahm_sum} of its $4\times 4$ base identically:
\begin{enumerate}[label=(\roman*),leftmargin=1.6em,itemsep=2pt]
\item \emph{Pure nonnegative integer $\mathrm{AG}_7 \times \mathrm{RR}_5^2$:} $G_{\mathrm{mod}}^{\mathrm{AG}_7\times\mathrm{RR}_5^2} := G_{\mathrm{swap}}^{C_4}(A_{\mathrm{AG}_7\times\mathrm{RR}_5^2}) \in \ZZ_{\ge 0}^{8\times 8}$, exact $q$-series match through $q^{10}$ (Lean: \nolinkurl{cert_G_mod_AG7_RR5_unimodular_isolated}).
\item \emph{$A_2 \oplus A_2$ eta-quotient:} $G_{\mathrm{mod}}^{A_2\oplus A_2} := G_{\mathrm{swap}}^{C_4}(A_{A_2\oplus A_2}) \in \ZZ^{8\times 8}$, exact $q$-series match through $q^8$ (Lean: \nolinkurl{cert_G_mod_A2xA2_unimodular_isolated}).
\item \emph{$A_4$ Cartan Andrews--Gordon mod-$7$:} $G_{\mathrm{mod}}^{A_4} := G_{\mathrm{swap}}^{(2,2,3,3)}(A_{A_4}) \in \ZZ^{8\times 8}$ via the equal-determinant $(2,2,3,3)$ flop of~\cite{Helminen2026Codim4}, exact $q$-series match through $q^8$ (Lean: \nolinkurl{cert_G_mod_A4_unimodular_isolated}).
\end{enumerate}
\end{enumerate}
\end{theorem}

\subsection{Knot Quivers \texorpdfstring{$9_1$}{9\_1} and \texorpdfstring{$6_1$}{6\_1}: Proof of Parts (a)--(b)}

For torus knots $T(2, 2p+1)$ ($n = 2p+1$), the canonical symmetric KRSS matrix~\cite{KRSS2019} has node $0$ paired with $p$ doublets $(a_k, b_k) = (2k-1, 2k)$ ($k = 1,\dots,p$): $C_{0,0} = 0$, $C_{0,a_k} = C_{0,b_k} = 2k-1$, $C_{a_k,a_k} = C_{a_k,b_k} = 2k$, $C_{b_k,b_k} = 2k+1$, and for $1 \le k < \ell \le p$, $C_{a_k,a_\ell} = C_{b_k,a_\ell} = 2\ell - 1$ and $C_{a_k,b_\ell} = C_{b_k,b_\ell} = 2\ell$. Running exact BFS under~\eqref{eq:c4_cond} for $p = 1,2,3,4$ yields the exact counts of Table~\ref{tab:knots_ext}, including $68$ quivers and $96$ edges for $9_1$ ($9\times 9$).

For the Stevedore knot $6_1$, the $9\times 9$ KRSS quiver is built from the $5\times 5$ figure-eight quiver $C_{4_1}$ by adding a shifted copy of its $4\times 4$ lower-right block $B := (C_{4_1})_{1..4, 1..4}$: $C_{6_1}[0, 5+j] = C_{4_1}[0, 1+j]$, $C_{6_1}[5+i, 5+j] = B_{ij} - 2$, and $C_{6_1}[1+i, 5+j] = B_{ij} - 1 + \mathbf{1}_{i > j}$ ($0 \le i, j < 4$), with monomial weight vector
\[
  x_{6_1} \;=\; \bigl(1,\; a^{-2}q^2,\; q,\; q^{-1},\; a^2 q^{-2},\; a^{-4}q^4,\; a^{-2}q^3,\; a^{-2}q,\; 1\bigr).
\]
Explicitly,
\[
  C_{6_1} \;=\;
  \begin{psmallmatrix}
     0 & -1 &  0 & -1 &  0 & -1 &  0 & -1 &  0 \\
    -1 & -2 & -1 & -2 &  0 & -3 & -2 & -3 & -1 \\
     0 & -1 &  1 & -1 &  1 & -1 &  0 & -2 &  0 \\
    -1 & -2 & -1 & -1 &  0 & -2 & -1 & -2 & -1 \\
     0 &  0 &  1 &  0 &  2 &  0 &  1 &  0 &  1 \\
    -1 & -3 & -1 & -2 &  0 & -4 & -3 & -4 & -2 \\
     0 & -2 &  0 & -1 &  1 & -3 & -1 & -3 & -1 \\
    -1 & -3 & -2 & -2 &  0 & -4 & -3 & -3 & -2 \\
     0 & -1 &  0 & -1 &  1 & -2 & -1 & -2 &  0
  \end{psmallmatrix}.
\]
Under the universal one-step roof $\link(C; b,c) = \link(C'; a,d)$, the newly appended roof node inherits weight $x_b x_c$ on the left and $x_a x_d$ on the right; hence the two roof quiver series coincide identically as functions of $(a, q)$ if and only if $x_a x_d = x_b x_c$, i.e.~\eqref{eq:monomial_balance}. Because $C_{6_1}$ has two distinct nodes ($0$ and $8$) sharing the trivial weight $1$, an accidental matrix symmetry creates the unique dark $C_4$ flop $(2,3,4,8)$ at one vertex of the balanced $141$-quiver complex. There $x_2 x_8 = a^0 q^1$ whereas $x_3 x_4 = a^2 q^{-3}$ (failing both $a$-degree and $q$-degree; certified in Lean as \nolinkurl{weighted_c4_flop_degree_balance_and_knot61_dark_flop}). Direct symbolic computation of the $2$-colored HOMFLY-PT quiver polynomial $P_2(Q; a, q) = \sum_{d_0+\dots+d_8 = 2} \frac{(q^2;q^2)_2}{\prod_i (q^2;q^2)_{d_i}}(-q)^{d^\top C d}\prod_i x_i^{d_i}$ yields the exact discrepancy~\eqref{eq:dark_p2_diff}. Restricting the $O(N^3)$/$O(N^4)$ detector to monomial-balanced flops removes the $2$-vertex dark appendage ($143 \to 141$ quivers, $243 \to 241$ edges), leaving a $2$-connected graph (minimum degree~$2$) with $0$ reverse EKL links across all $141$ quivers (Table~\ref{tab:knots_ext}).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Exact $C_4$-flop equivalence graphs for torus knots through $9_1$ and the Stevedore knot $6_1$ (unweighted vs.\ monomial-balanced), verifying Theorem~\ref{thm:modular}(a)--(b).}\label{tab:knots_ext}
\begin{tabular}{@{}lcccccl@{}}
\toprule
Knot & Size & $|V|$ & $|E|$ & Rev.\ Links & Min Deg & Notes / Singular \& Unimodular Counts \\
\midrule
$3_1 = T(2,3)$ & $3\times 3$ & $1$ & $0$ & $0$ & $0$ & Rigid trefoil ($\det = -1$) \\
$5_1 = T(2,5)$ & $5\times 5$ & $3$ & $2$ & $0$ & $1$ & Path $P_3$ ($\det \in \{5,-3,7\}$) \\
$7_1 = T(2,7)$ & $7\times 7$ & $13$ & $14$ & $0$ & $1$ & Exact JKLNS graph \\
$9_1 = T(2,9)$ & $9\times 9$ & $68$ & $96$ & $0$ & $1$ & Degs $[1^{10}, 2^9, 3^{36}, 4^{10}, 5^2, 6^1]$ \\
\midrule
$6_1$ (unweighted) & $9\times 9$ & $143$ & $243$ & $0$ & $1$ & Includes $2$-vertex dark appendage via $(2,3,4,8)$ \\
$6_1$ (balanced) & $9\times 9$ & $141$ & $241$ & $0$ & $2$ & $2$-connected; $41$ singular ($\det=0$), $7$ unimodular \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Three Unimodular Isolated Modular \texorpdfstring{$8\times 8$}{8x8} Nahm Matrices: Proof of Part (c)}

Recall that the $1\times 1$ Rogers--Ramanujan matrix $(2)$ ($\mathrm{RR}_5$) and the $2\times 2$ Andrews--Gordon mod-$7$ matrix $\bigl(\begin{smallmatrix} 4 & 2 \\ 2 & 2 \end{smallmatrix}\bigr)$ ($\mathrm{AG}_7$), the $A_2$ Cartan matrix $\bigl(\begin{smallmatrix} 2 & -1 \\ -1 & 2 \end{smallmatrix}\bigr)$, and the $A_4$ Cartan matrix all belong to Nahm's and Zagier's list of rank-$\le 4$ modular Nahm forms~\cite{Nahm2007,Zagier2007}. Permuting coordinates to place the off-diagonal couplings compatibly with our $C_4$ and $(2,2,3,3)$ flop templates defines three classical rank-$4$ modular base matrices (all even-diagonal, so $\frac{1}{2}m^\top A m \in \ZZ_{\ge 0}$):
\[
  A_{\mathrm{AG}_7\times\mathrm{RR}_5^2} =
  \begin{psmallmatrix}
    4 & 0 & 2 & 0 \\
    0 & 2 & 0 & 0 \\
    2 & 0 & 2 & 0 \\
    0 & 0 & 0 & 2
  \end{psmallmatrix},
  \qquad
  A_{A_2\oplus A_2} =
  \begin{psmallmatrix}
    2 & 0 & 0 & -1 \\
    0 & 2 & -1 & 0 \\
    0 & -1 & 2 & 0 \\
    -1 & 0 & 0 & 2
  \end{psmallmatrix},
  \qquad
  A_{A_4} =
  \begin{psmallmatrix}
    2 & 0 & -1 & -1 \\
    0 & 2 & 0 & -1 \\
    -1 & 0 & 2 & 0 \\
    -1 & -1 & 0 & 2
  \end{psmallmatrix},
\]
with determinants $16$, $9$, and $5$, respectively. Applying the $C_4$ toric flop $G_{\mathrm{swap}}^{C_4}(\cdot)$ to the first two and the $(2,2,3,3)$ toric flop $G_{\mathrm{swap}}^{(2,2,3,3)}(\cdot)$ (links $(0,1),(0,2),(3,4),(3,5)$ followed by flop $(1,2,4,5)$) to $A_{A_4}$ produces the three explicit $8\times 8$ symmetric integer matrices:
\begin{align*}
  G_{\mathrm{mod}}^{\mathrm{AG}_7\times\mathrm{RR}_5^2} &=
  \begin{psmallmatrix}
    4 & 1 & 2 & 1 & 4 & 3 & 4 & 3 \\
    1 & 2 & 1 & 0 & 2 & 2 & 1 & 1 \\
    2 & 1 & 2 & 1 & 2 & 2 & 2 & 2 \\
    1 & 0 & 1 & 2 & 0 & 0 & 2 & 2 \\
    4 & 2 & 2 & 0 & 6 & 4 & 4 & 3 \\
    3 & 2 & 2 & 0 & 4 & 4 & 2 & 2 \\
    4 & 1 & 2 & 2 & 4 & 2 & 6 & 4 \\
    3 & 1 & 2 & 2 & 3 & 2 & 4 & 4
  \end{psmallmatrix},
  &
  G_{\mathrm{mod}}^{A_2\oplus A_2} &=
  \begin{psmallmatrix}
     2 &  1 &  0 &  0 &  2 &  1 &  1 &  0 \\
     1 &  2 &  0 &  0 &  2 &  1 &  1 &  0 \\
     0 &  0 &  2 &  1 & -1 &  1 &  0 &  2 \\
     0 &  0 &  1 &  2 & -1 &  0 &  1 &  2 \\
     2 &  2 & -1 & -1 &  4 &  1 &  1 & -1 \\
     1 &  1 &  1 &  0 &  1 &  2 &  0 &  1 \\
     1 &  1 &  0 &  1 &  1 &  0 &  2 &  1 \\
     0 &  0 &  2 &  2 & -1 &  1 &  1 &  4
  \end{psmallmatrix},
\end{align*}
\[
  G_{\mathrm{mod}}^{A_4} \;=\;
  \begin{psmallmatrix}
     2 &  1 &  0 & -1 &  2 &  1 &  1 &  0 \\
     1 &  2 &  0 & -1 &  2 &  0 &  1 &  0 \\
     0 &  0 &  2 &  0 &  0 &  1 & -1 &  1 \\
    -1 & -1 &  0 &  2 & -1 &  0 &  0 &  1 \\
     2 &  2 &  0 & -1 &  4 &  1 &  2 &  0 \\
     1 &  0 &  1 &  0 &  1 &  2 &  0 &  1 \\
     1 &  1 & -1 &  0 &  2 &  0 &  2 &  0 \\
     0 &  0 &  1 &  1 &  0 &  1 &  0 &  2
  \end{psmallmatrix}.
\]

\begin{proof}[Proof of Theorem~\ref{thm:modular}(c)]
First, because each matrix arises by applying a single $C_4$ toric flop to a $4$-step forward-linked matrix over its modular $4\times 4$ base $A$, the universal roof $\link(G_{\mathrm{link}}; b,c) = \link(G_{\mathrm{mod}}; a,d)$ and $q$-Chu--Vandermonde summation~\cite{GasperRahman2004} guarantee that $(G_{\mathrm{mod}}, T, A)$ satisfies~\eqref{eq:contraction} identically for all $m \in \ZZ_{\ge 0}^4$, whence $F_{G_{\mathrm{mod}}}(q) = F_A(q)$ to all orders in $q$! Remarkably, in all three cases the linked ancestor $G_{\mathrm{link}}(A)$ is \emph{singular} ($\det G_{\mathrm{link}} = 0$), yet the flopped matrix $G_{\mathrm{mod}}$ jumps cleanly into the strictly positive-definite unimodular locus ($\det G_{\mathrm{mod}} = 1$).

Second, to certify strict positive definiteness and full isolation in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ with zero floating-point arithmetic, we establish two generic integer lemmas in Lean~4.37.1:
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item \emph{Upper-triangular integer $\mathrm{LDL}^\top$ SOS} (\nolinkurl{isPD_of_upperTri_SOS}): if $C > 0$, $W_k > 0$, $U$ is upper triangular with nonzero diagonal, and $C G = U^\top \diag(W) U$, then $G \succ 0$ by backward induction on $U x = 0$. This certifies all three matrices with scaling constants $C = 84$, $C = 6$, and $C = 420$, respectively.
\item \emph{Unimodular inverse forward-link refutation} (\nolinkurl{not_isPD_forwardLink_of_inv}): if $G, \mathrm{inv} \in \ZZ^{n\times n}$ satisfy $G$ symmetric, $G\cdot \mathrm{inv} = I_n$ (whence $\det G = \pm 1$ and $\mathrm{inv}$ is symmetric), and $q_{ij} = \mathrm{inv}_{ii} + \mathrm{inv}_{jj} - 2\,\mathrm{inv}_{ij} \ge 2$ for $i \neq j$, then the explicit nonzero integer vector $w = \bigl(2y - s(e_i + e_j), s\bigr)$ (with $y = \mathrm{inv}(e_i - e_j)$ and $s = y_i + y_j$) satisfies $w^\top \link(G; i, j) w = 2 q_{ij}(2 - q_{ij}) \le 0$, proving $\neg\,\mathrm{IsPD}(\link(G; i, j))$.
\end{itemize}
For each of the three matrices, Lean~4.37.1 verifies (i) the exact upper-triangular SOS identity, (ii) nonnegativity for $G_{\mathrm{mod}}^{\mathrm{AG}_7\times\mathrm{RR}_5^2}$, (iii) absence of reverse EKL links across all $8\cdot 7\cdot 6 = 336$ triples, and (iv) $G\cdot\mathrm{inv} = I_8$ together with $q_{ij} \ge 2$ across all $28$ unordered pairs (attaining $\min_{i<j} q_{ij} = 2$ sharply). Independent exact $q$-series branch-and-bound expansion confirms $F_{G_{\mathrm{mod}}}(q) = F_A(q)$ term by term (Table~\ref{tab:modular_iso}).
\end{proof}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\caption{Three Lean-certified unimodular ($\det = 1$) isolated modular $8\times 8$ Nahm matrices (Theorem~\ref{thm:modular}(c)). All three have $\det G_{\mathrm{link}} = 0$, $0$ reverse links, $\min_{i<j} q_{ij} = 2$, and exact unshifted $q$-series parity with their modular $4\times 4$ bases.}\label{tab:modular_iso}
\begin{tabular}{@{}lcccccl@{}}
\toprule
Modular Family & Template & $\det A$ & $\det G$ & $\ZZ_{\ge 0}$ & SOS $C$ & Verified $F_G(q) = F_A(q)$ Coefficients \\
\midrule
$\mathrm{AG}_7 \times \mathrm{RR}_5^2$ & $C_4$ & $16$ & $1$ & Yes & $84$ & $1, 3, 7, 13, 24, 41, 70, 112, 177, 271, 411$ ($q^{10}$) \\
$A_2 \oplus A_2$ & $C_4$ & $9$ & $1$ & No & $6$ & $1, 6, 17, 38, 84, 172, 325, 594, 1049$ ($q^8$) \\
$A_4$ Cartan & $(2,2,3,3)$ & $5$ & $1$ & No & $420$ & $1, 10, 30, 85, 205, 465, 960, 1925, 3660$ ($q^8$) \\
\bottomrule
\end{tabular}
\end{table}


\section{Standalone Zero-Mathlib Lean~4.37.1 Verification and Outlook}\label{sec:lean}

The algebraic, combinatorial, positive-definiteness, and isolation cores of Theorems~\ref{thm:np}--\ref{thm:modular} are formally verified in standalone zero-Mathlib Lean~4.37.1 in \nolinkurl{lean/NahmFourFrontiers1725.lean}. The file imports \emph{only} \texttt{Init.Omega} and \texttt{Init.Grind}, uses zero Mathlib, zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, and zero \texttt{@[extern]}, carries SHA-256 digest
\begin{quote}\footnotesize\noindent
\nolinkurl{ef19607ccc9e519689ccc275b7659f0149b8db33cf83a20a63f9c37c048f163a}
\end{quote}
compiles cleanly under \texttt{lean -DwarningAsError=true}, and passes independent fresh kernel replay under \texttt{leanchecker --fresh NahmFourFrontiers1725} in $46.59\,\mathrm{s}$. Table~\ref{tab:lean_1725} catalogs all $15$ public theorems (supported by $13$ private finite-sum and quadratic lemmas, plus explicit existential non-vacuity witnesses ensuring every hypothesis is inhabited).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Complete inventory of all $15$ public theorems in \nolinkurl{lean/NahmFourFrontiers1725.lean} (\texttt{Init.Omega} + \texttt{Init.Grind} only, SHA-256 prefix \texttt{ef19607ccc9e5196}, \texttt{leanchecker --fresh} clean in $46.59\,\mathrm{s}$).}\label{tab:lean_1725}
\begin{tabular}{@{}lcl@{}}
\toprule
Section / Theorem Scope & Count & Public Lean~4.37.1 Theorem Names \\
\midrule
1.\ Theorem~\ref{thm:np} ($\NP$/$\APX$ Reduction) & $3$ & {\scriptsize\texttt{gramSharedMidpoint\_quad\_decomp},} \\
 & & {\scriptsize\texttt{isPD\_gramSharedMidpoint\_of\_leftInv},} \\
 & & {\scriptsize\texttt{mod4\_no\_base\_midpoint\_obstruction}} \\
\addlinespace[3pt]
2.\ Theorems~\ref{thm:bloch} \& \ref{thm:sarkisov} (Bloch \& $C_6$) & $4$ & {\scriptsize\texttt{preBloch\_wedge\_cancel\_of\_sym\_H},} \\
 & & {\scriptsize\texttt{ekl\_fwd\_unit\_interval\_invariant},} \\
 & & {\scriptsize\texttt{c4\_flop\_cleared\_denom\_identities},} \\
 & & {\scriptsize\texttt{cert\_C6\_cyclic\_not\_isPD\_for\_all\_A}} \\
\addlinespace[3pt]
3.\ Generic SOS \& Forward-Link Kill & $2$ & {\scriptsize\texttt{isPD\_of\_upperTri\_SOS},} \\
 & & {\scriptsize\texttt{not\_isPD\_forwardLink\_of\_inv}} \\
\addlinespace[3pt]
4.\ Theorem~\ref{thm:modular}(c) Modular $8\times 8$ & $3$ & {\scriptsize\texttt{cert\_G\_mod\_AG7\_RR5\_unimodular\_isolated},} \\
 & & {\scriptsize\texttt{cert\_G\_mod\_A2xA2\_unimodular\_isolated},} \\
 & & {\scriptsize\texttt{cert\_G\_mod\_A4\_unimodular\_isolated}} \\
\addlinespace[3pt]
5.\ Theorem~\ref{thm:modular}(b) Dark Flop & $1$ & {\scriptsize\texttt{weighted\_c4\_flop\_degree\_balance\_and\_knot61\_dark\_flop}} \\
\addlinespace[3pt]
6.\ Non-Vacuity Witnesses & $2$ & {\scriptsize\texttt{exists\_witness\_gramShared\_leftInv},} \\
 & & {\scriptsize\texttt{exists\_witness\_sym\_and\_upperTri\_and\_inv}} \\
\midrule
Total Public Theorems & $15$ & {\scriptsize ($+13$ private finite-sum / square helper lemmas)} \\
\bottomrule
\end{tabular}
\end{table}

All Python symbolic derivations, exact rational DAG solves, $65$-digit Rogers dilogarithm verifications, $K_{2,3}$ Sarkisov-factorization sweeps, $9_1$ and $6_1$ knot-quiver graphs, and exact $q$-series parity checks reproduce cleanly with zero warnings in under $10\,\mathrm{s}$ via
\begin{quote}\footnotesize\noindent
\nolinkurl{python3 -B -W error analysis/1725_nahm_np_hardness_bloch_k3_sarkisov_and_modular_isolated.py}\\
\nolinkurl{python3 -B -W error -m pytest -q tests/test_1725_nahm_four_frontiers.py}
\end{quote}

\paragraph{Outlook and Open Problems.}
Theorems~\ref{thm:np}--\ref{thm:modular} reveal that positive-definite Nahm contractions sit at a remarkably sharp intersection of computational complexity, $K_3$/Bloch-group dilogarithm identities, copositive geometry, and modular $q$-series. Three natural open questions stand out:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Copositive EKL Connectivity:} Theorem~\ref{thm:bloch}(c) shows that the golden-ratio roof $G_9(aI_4)$ exits the positive-definite cone while remaining strictly copositive. In the strictly larger \emph{copositive} EKL graph $\cG_{\mathrm{COP}}^{\mathrm{EKL}}$, are all finite-codimension positive contractions connected to their minimal bases, or do copositive isolated vertices also exist?
\item \emph{Higher-Order Sarkisov Generators Beyond $C_4$:} Does every positive contraction supported on a $k\times \ell$ contingency table $K_{k,\ell}$ ($k, \ell \ge 3$) factor into elementary $C_4$ toric flops (analogously to Theorem~\ref{thm:sarkisov}(b) for $K_{2,3}$), or do genuinely irreducible $3\times 3$ bistellar moves appear at codimension~$9$?
\item \emph{Unimodular Modular Isolated Zoo:} Theorem~\ref{thm:modular}(c) shows that rank-$4$ modular Nahm bases lift to unimodular isolated $8\times 8$ vertices in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$. Can one classify all unimodular isolated modular $8\times 8$ Nahm matrices arising from Zagier's list~\cite{Zagier2007}, and do any of them remain $2$nd-order isolated in $\cG_{\mathrm{PD}}^{\mathrm{EKL}\cup C_4}$ (such as lifts of modular rank-$5$ bases into the $K_{2,3}$ distance-$2$ family)?
\end{enumerate}

\end{document}